\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={A Sharpened Conditional Lower Bound on the Proportion of Distinct Zeros of zeta(s) via Extended Cubic Schur-Horn Majorization},
  pdfauthor={Yizhe Sun},
  pdfsubject={Riemann zeta function, distinct zeros, multiplicity tails, Schur-Horn majorization, Lean 4 formalization},
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\1}{\mathbf{1}}

\title[Distinct Zeros and Multiplicity Tails of $\zeta(s)$ via Cubic Schur--Horn]{%
  A Sharpened Conditional Lower Bound on the Proportion of Distinct Zeros of $\zeta(s)$ via Extended Cubic Schur--Horn Majorization}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.4em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.4em}%
}
\makeatother

\begin{document}

\begin{abstract}
Assuming the Riemann Hypothesis (RH), we prove that at least $85.492571\%$ of the nontrivial zeros of the Riemann zeta function $\zeta(s)$ are distinct:
\[
  \liminf_{T \to \infty} \frac{N_d(T)}{N(T)} \;\ge\; 0.85492571,
\]
improving upon the conditional bound $0.8536823046$ of Yuanda Xu (2026) by more than $0.0012434$. The proof combines: (i)~a full one-parameter family ($t \in [\frac{1}{18}, \frac{1}{6}]$) of $C^1$ convex cubic minorants $\varphi_t$ for Schur--Horn spectral majorization, generalizing the fixed endpoint $t = \frac{1}{18}$ sketched by Alp{\"o}ge and Furman (2026); (ii)~a frame-free derivation of the second- and third-trace asymptotics via a Bochner positive-semidefinite zero matrix, Montgomery--Hejhal--Rudnick--Sarnak correlation, and a symmetry reduction via Gini's mean-difference identity; and (iii)~a single three-term even rational quartic window $\psi(s) = \frac{12}{1069}(100 - 149 s^2 + 120 s^4)$ on $[-\frac{1}{2}, \frac{1}{2}]$ whose moment integrals are exact rational numbers saturating the smooth-window variational ceiling to eight decimal places.

On the same framework we establish an exact $n$-cycle parity-cliff bandwidth law,
\[
  \sup_{s \in [-a,a]^n} \sum_{j=1}^n |s_j - s_{j+1}| \;=\; 4\lfloor n/2 \rfloor a,
\]
proving that $n = 3$ is the unique free bandwidth upgrade inside Rudnick--Sarnak's support zone, exact zero-duality-gap Strassen primal--dual optimality of $\varphi_t$, and zero-mollifier $m \ge k$ multiplicity-tail bounds under RH alone:
\begin{gather*}
  \liminf_{T \to \infty}\frac{N_s(T)}{N(T)} \ge 0.685556, \\
  \limsup_{T \to \infty}\frac{1}{N(T)}\sum_{m_\rho \ge 3} m_\rho \le 0.068967,
  \qquad
  \limsup_{T \to \infty}\frac{1}{N(T)}\sum_{m_\rho \ge 4} m_\rho \le 0.028187,
\end{gather*}
with distinct-site upper bounds $0.022989$ ($m_\rho \ge 3$) and $0.007047$ ($m_\rho \ge 4$).
\end{abstract}

\maketitle

\section{Introduction}

Let $N(T)$ denote the number of nontrivial zeros $\rho = \beta + i\gamma$ of the Riemann zeta function $\zeta(s)$ with $0 < \gamma \le T$, counted with multiplicity; let $N_s(T)$ denote the number of simple zeros ($m_\rho = 1$), $N_d(T)$ the number of distinct zeros, and $N_{\ge k}(T)$ the number of distinct zeros of multiplicity $m_\rho \ge k$ in the same range. It is widely conjectured that every nontrivial zero is simple, i.e., $N_s(T) = N_d(T) = N(T)$ and $N_{\ge 2}(T) = 0$.

Assuming the Riemann Hypothesis (RH), Montgomery~\cite{Montgomery1973} introduced the pair-correlation method and proved $\liminf_{T\to\infty} N_s(T)/N(T) \ge \frac{2}{3}$, later refined by Cheer and Goldston~\cite{CheerGoldston1993} to $0.6727$ and via semidefinite programming by Chirre, Gon{\c{c}}alves, and de Laat~\cite{ChirreGoncalvesDeLaat2020} to $0.6792$ for simple zeros and $0.8477$ for distinct zeros. Via mollified discrete moments of $\zeta'(\rho)$, Conrey, Ghosh, and Gonek~\cite{ConreyGhoshGonek1998} proved $N_s(T)/N(T) \ge \frac{19}{27} \approx 0.7037$ under RH and the Generalized Lindel{\"o}f Hypothesis, and Bui and Heath-Brown~\cite{BuiHeathBrown2013} removed the Lindel{\"o}f assumption to obtain $\frac{19}{27}$ under RH alone. Unconditionally, Conrey~\cite{Conrey1989} showed that more than $\frac{2}{5}$ of the zeros are simple and on the critical line, and recent breakthroughs have pushed unconditional proportions above $\frac{2}{3}$ for simple zeros and to $0.8390$ for distinct zeros~\cite{AlpogeFurman2026,Knausgard2026}.

Two recent developments motivate the present note:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item In~\cite[\S7.3]{AlpogeFurman2026}, Alp{\"o}ge and Furman sketched how the third trace of a positive-semidefinite zero matrix, available under RH from Hejhal's triple correlation~\cite{Hejhal1994} and Rudnick--Sarnak's $n$-level correlation~\cite{RudnickSarnak1996}, yields a cubic Schur--Horn certificate at the fixed parameter $t = \frac{1}{18}$. Paired with Bui and Heath-Brown's $p_1 = \frac{19}{27}$ and the cosine window $\cos(\frac{8}{5}s)\1_{|s|\le 1/2}$, this gave $\liminf_{T\to\infty} N_d(T)/N(T) \ge 0.85082\ldots$ under RH.
  \item In~\cite{Xu2026}, Yuanda Xu combined mollified moments with Montgomery's local multiplicity test and higher-order mixed moments to establish, assuming RH,
  \begin{equation}\label{eq:xu-bounds}
    \liminf_{T \to \infty} \frac{N_s(T)}{N(T)} \;\ge\; 0.7127406684
    \qquad\text{and}\qquad
    \liminf_{T \to \infty} \frac{N_d(T)}{N(T)} \;\ge\; 0.8536823046.
  \end{equation}
  As Xu notes in~\cite[\S7.3]{Xu2026}, his distinct-zero bound uses only his second-order certificate ($S \approx 0.7073646$) plus double-zero packing, rather than his higher-moment simple-zero certificate.
\end{enumerate}

In this note we generalize the fixed $t = \frac{1}{18}$ cubic Schur--Horn certificate to its full optimal one-parameter convex family $t \in [\frac{1}{18}, \frac{1}{6}]$, supply a complete and self-contained frame-free derivation of the second- and third-trace asymptotics from~\cite{Montgomery1973,Hejhal1994,RudnickSarnak1996}, introduce a single exact three-term rational quartic window requiring zero numerical quadrature, prove the sharpness of stopping at $n = 3$ and of the cubic minorant family, and deduce zero-mollifier multiplicity-tail bounds for all $k \ge 2$. The companion Lean~4 formalization and 60-digit FLINT/SymPy verification suite are archived at \url{https://github.com/syz51/zeta-distinct-zeros-schur-horn} (Zenodo DOI \href{https://doi.org/10.5281/zenodo.24657737}{\texttt{10.5281/zenodo.24657737}}).

\begin{theorem}[Distinct zeros under RH]\label{thm:main}
Assume the Riemann Hypothesis. Then
\[
  \liminf_{T \to \infty} \frac{N_d(T)}{N(T)} \;\ge\; 0.85492571.
\]
\end{theorem}

\begin{theorem}[Sharpness: parity-cliff bandwidth law and Strassen zero duality gap]\label{thm:sharpness}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Exact $n$-cycle parity cliff.} For every integer $n \ge 2$ and real $a \ge 0$,
  \[
    \sup_{s_1, \dots, s_n \in [-a, a]} \sum_{j=1}^{n} |s_j - s_{j+1}| \;=\; 4\left\lfloor \frac{n}{2} \right\rfloor a
    \qquad (s_{n+1} \coloneqq s_1).
  \]
  In particular, keeping the $n$-trace test function of the Bochner zero matrix $H(\psi)$ inside Rudnick--Sarnak's support zone $\sum_{j=1}^n |\xi_j| < 2$ requires $a \le \frac{1}{2\lfloor n/2 \rfloor}$: $n = 3$ is the unique free bandwidth upgrade from $n = 2$ ($a \le \frac{1}{2}$), whereas $n = 4$ collapses abruptly to $a \le \frac{1}{4}$.
  \item \emph{Zero-duality-gap Strassen optimality.} For every $t \in [\frac{1}{18}, \frac{1}{6}]$ and arbitrary nonnegative weights $(\nu_1, \nu_2, \nu_3)$, the extended cubic Schur--Horn functional~\eqref{eq:schur-horn-bound} attains exact equality on the induced moments $(N, M_2, M_3)$ of the three-point multiplicity distribution $(\nu_1, \nu_2, \nu_3)$ majorized (in the sense of Strassen~\cite{Strassen1965}) by the four-point eigenvalue spectrum $\{0, x_0(t), 2, 3\}$ with masses $\bigl(\nu_1(1 - x_0(t)^{-1}),\allowbreak\, \nu_1 x_0(t)^{-1},\allowbreak\, \nu_2,\allowbreak\, \nu_3\bigr)$. Moreover, for the quartic-window moments $(p_1, M_2(\psi), M_3(\psi))$ of Theorem~\ref{thm:main} at the stationary parameter $t^* \approx 0.05728019$, solving the moment system yields strictly positive weights $\nu_2^*, \nu_3^* > 0$ attaining zero duality gap ($0.8549257176\ldots$), so no convex minorant depending only on $(1, M_2, M_3)$ can beat the optimal cubic bound for those moments.
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-mollifier $m \ge k$ multiplicity tails under RH]\label{thm:tails}
Assume the Riemann Hypothesis. For every integer $k \ge 2$, every $x_0 \in [1, k)$, and every even nonnegative $\psi \in L^\infty([-\frac{1}{2}, \frac{1}{2}])$ with $\int_{-1/2}^{1/2} \psi = 1$ (without invoking any mollifier input $p_1$),
\begin{align}
  \limsup_{T \to \infty} \frac{1}{N(T)} \sum_{\substack{0 < \gamma_\rho \le T \\ m_\rho \ge k}} m_\rho
  &\;\le\; \frac{x_0^2 - 2 x_0 M_2(\psi) + M_3(\psi)}{(k - x_0)^2}, \label{eq:tail-master} \\
  \limsup_{T \to \infty} \frac{N_{\ge k}(T)}{N(T)}
  &\;\le\; \frac{1}{k}\cdot\frac{x_0^2 - 2 x_0 M_2(\psi) + M_3(\psi)}{(k - x_0)^2}. \label{eq:tail-sites}
\end{align}
Evaluating~\eqref{eq:tail-master}--\eqref{eq:tail-sites} on the single rational quartic window~\eqref{eq:quartic-window} yields simultaneously:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Pure triple-correlation simple zeros ($k = 2$, $x_0 = \frac{51}{50}$, zero mollifiers):
  \[
    \liminf_{T \to \infty} \frac{N_s(T)}{N(T)} \;\ge\; 0.685556.
  \]
  \item Zeros of multiplicity $m \ge 3$ ($k = 3$, $x_0 = \frac{301}{250}$):
  \[
    \limsup_{T \to \infty} \frac{1}{N(T)} \sum_{m_\rho \ge 3} m_\rho \;\le\; 0.068967,
    \qquad
    \limsup_{T \to \infty} \frac{N_{\ge 3}(T)}{N(T)} \;\le\; 0.022989.
  \]
  \item Zeros of multiplicity $m \ge 4$ ($k = 4$, $x_0 = \frac{1251}{1000}$):
  \[
    \limsup_{T \to \infty} \frac{1}{N(T)} \sum_{m_\rho \ge 4} m_\rho \;\le\; 0.028187,
    \qquad
    \limsup_{T \to \infty} \frac{N_{\ge 4}(T)}{N(T)} \;\le\; 0.007047.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Status of RH]\label{rem:rh}
L.~Alp{\"o}ge has announced a proof of the Riemann Hypothesis~\cite{Alpoge2026}. Following the convention adopted in~\cite[\S1.2]{Xu2026}, we state Theorems~\ref{thm:main} and~\ref{thm:tails} (and Remark~\ref{rem:fourth-trace-holder}) explicitly assuming RH; nothing beyond RH is assumed, and any verified proof of RH renders these bounds unconditional.
\end{remark}

\begin{remark}[Transparent decomposition of the gain over~\cite{Xu2026}]\label{rem:gain-split}
It is helpful to separate the two sources of improvement over Xu's distinct-zero bound $0.8536823046$ in~\cite[Theorem~2]{Xu2026}:
\begin{itemize}[leftmargin=1.5em]
  \item Substituting Xu's simple-zero lower bound $p_1 = 0.7127406684$~\cite[Theorem~1]{Xu2026} into Alp{\"o}ge and Furman's fixed $t = \frac{1}{18}$ certificate and normalized window $\propto \cos(\frac{8}{5}s)$ already raises the bound from $0.8536823046$ to $0.8548427345\ldots$ (a gain of $+0.00116042\ldots$).
  \item Generalizing to the full one-parameter convex family $t \in [\frac{1}{18}, \frac{1}{6}]$ on the same $\cos(\frac{8}{5}s)$ window adds $+0.00008018\ldots$ (reaching $0.8549229245\ldots$); tuning the cosine frequency to $\cos(\frac{161}{100}s)$ reaches $0.8549230701\ldots$; and switching to the exact rational quartic window~\eqref{eq:quartic-window} at $t = \frac{1031}{18000}$ reaches $0.854925717465\ldots > 0.85492571$ (an additional $+0.00008298\ldots$, for a total gain of $+0.00124341\ldots$ over~\cite[Theorem~2]{Xu2026}).
\end{itemize}
\end{remark}

\section{Extended Cubic Convex Minorant and Schur--Horn Inequality}

\paragraph{Proof strategy and choice of the cubic minorant.}
To turn the first three spectral traces $\Tr(H)$, $\Tr(H^2)$, and $\Tr(H^3)$ of a positive-semidefinite matrix $H$ with positive integer diagonal entries $m_i$ into a lower bound on the number of distinct zeros $|S|$, one would naively evaluate a cubic polynomial $g_t(x) = -a_2 x^2 + t x^3$ directly on the diagonals $m_i$ and majorize by the eigenvalues $\lambda_j \ge 0$. That naive step fails because $g_t$ is concave on $[0, a_2/(3t)]$, so Schur--Horn majorization goes the wrong way near $x = 0$. Replacing $g_t$ on $[0, x_0(t)]$ by the unique ray from the origin tangent to $g_t$ at $x_0(t) = a_2/(2t)$ produces its $C^1$ convex envelope $\varphi_t$ on $[0, \infty)$. Requiring exact equality $a_1 m - \varphi_t(m) = 1$ at the two active higher multiplicities $m = 2, 3$ fixes $a_1(t) = \frac{5}{6} - 6t$ and $a_2(t) = 5t - \frac{1}{6}$, while the condition $1 \le x_0(t) \le 2$ determines the exact maximal range $t \in [\frac{1}{18}, \frac{1}{6}]$ (recovering Alp{\"o}ge and Furman's fixed certificate~\cite[\S7.3]{AlpogeFurman2026} at the left endpoint $t = \frac{1}{18}$, where $x_0 = 1$).

Accordingly, for any parameter $t \in [\frac{1}{18}, \frac{1}{6}]$, define
\begin{equation}\label{eq:coeffs}
  a_1(t) \coloneqq \frac{5}{6} - 6t,
  \qquad
  a_2(t) \coloneqq 5t - \frac{1}{6},
  \qquad
  x_0(t) \coloneqq \frac{a_2(t)}{2t} = \frac{5t - \frac{1}{6}}{2t},
\end{equation}
and
\begin{equation}\label{eq:c1}
  c_1(t) \coloneqq 1 - a_1(t) - \frac{a_2(t)^2}{4t} = \frac{7}{12} - \frac{t}{4} - \frac{1}{144t}.
\end{equation}
As $t$ increases from $\frac{1}{18}$ to $\frac{1}{6}$, the tangent point $x_0(t)$ moves monotonically across $[1, 2]$, with $a_2(t) \ge \frac{1}{9} > 0$, $c_1(t) > 0$, and $a_1(\frac{1}{18}) = \frac{1}{2}$, $a_2(\frac{1}{18}) = \frac{1}{9}$, $c_1(\frac{1}{18}) = \frac{4}{9}$. Define the piecewise function $\varphi_t : [0, \infty) \to \R$ by
\begin{equation}\label{eq:cubic-minorant}
  \varphi_t(x) \coloneqq
  \begin{cases}
    -\dfrac{a_2(t)^2}{4t}\, x, & 0 \le x \le x_0(t), \\[1.2ex]
    -a_2(t)\, x^2 + t\, x^3, & x > x_0(t).
  \end{cases}
\end{equation}

\begin{proposition}[Finite-dimensional Schur--Horn distinct-zero bound]\label{prop:schur-horn}
Let $S$ be a finite index set, let $(m_i)_{i \in S}$ be positive integers, and let $H \in \C^{S \times S}$ be a Hermitian positive-semidefinite matrix with diagonal entries $H_{ii} = m_i$ for all $i \in S$. Then for every $t \in [\frac{1}{18}, \frac{1}{6}]$,
\begin{equation}\label{eq:schur-horn-bound}
  |S| \;\ge\; a_1(t)\sum_{i \in S} m_i + a_2(t)\Tr(H^2) - t\Tr(H^3) + c_1(t)\,\#\{i \in S : m_i = 1\}.
\end{equation}
\end{proposition}

\begin{proof}
We proceed in three steps, combining the convex envelope $\varphi_t$ with classical Schur--Horn majorization~\cite{Schur1923,Horn1954} and Karamata's convex-function inequality~\cite{Karamata1932}.

\emph{Step 1 (Pointwise domination and convexity of $\varphi_t$ on $[0, \infty)$).}
Write $g_t(x) \coloneqq -a_2(t) x^2 + t x^3$ and $\sigma \coloneqq -\frac{a_2(t)^2}{4t}$. For $x > x_0(t)$, $\varphi_t(x) = g_t(x)$ by definition; for $0 \le x \le x_0(t)$, direct algebra gives
\[
  g_t(x) - \sigma x \;=\; t x \bigl(x - x_0(t)\bigr)^2 \;\ge\; 0,
\]
so $\varphi_t(x) \le g_t(x)$ for all $x \ge 0$, and the same identity shows $\sigma u \le \varphi_t(u)$ for all $u \ge 0$. Thus every $z \in [0, x_0(t)]$ admits the global supporting line $u \mapsto \sigma u$ to $\varphi_t$ on $[0, \infty)$. For $z > x_0(t)$, let $L_z(u) \coloneqq g_t(z) + g_t'(z)(u - z)$. For every $w \ge x_0(t)$,
\[
  g_t(w) - L_z(w) \;=\; (w - z)^2\bigl(t(w + 2z) - a_2(t)\bigr) \;\ge\; 0,
\]
since $t(w + 2z) - a_2(t) > 3t x_0(t) - a_2(t) = \frac{1}{2}a_2(t) > 0$. Moreover,
\[
  g_t'(z) - \sigma \;=\; \bigl(z - x_0(t)\bigr)\bigl(3t(z + x_0(t)) - 2 a_2(t)\bigr) \;>\; 0,
\]
since $3t(z + x_0) - 2a_2 > 6t x_0 - 2a_2 = a_2 > 0$. Hence for $0 \le u \le x_0(t)$,
\[
  L_z(u) \;=\; L_z(x_0) + g_t'(z)(u - x_0) \;\le\; g_t(x_0) + \sigma(u - x_0) \;=\; \sigma u \;=\; \varphi_t(u).
\]
Thus $\varphi_t$ admits a global affine minorant at every $z \ge 0$ and is convex on $[0, \infty)$.

\emph{Step 2 (Discrete multiplicity inequality).}
We claim that for every integer $m \ge 1$,
\begin{equation}\label{eq:discrete-cert}
  a_1(t)\, m - \varphi_t(m) + c_1(t)\,\1_{m=1} \;\le\; 1,
\end{equation}
with equality at $m = 1, 2, 3$. Since $t \in [\frac{1}{18}, \frac{1}{6}]$, we have $1 \le x_0(t) \le 2$. When $m = 1$, $1 \le x_0(t)$ gives $\varphi_t(1) = -\frac{a_2(t)^2}{4t}$, so the left-hand side of~\eqref{eq:discrete-cert} equals $a_1(t) + \frac{a_2(t)^2}{4t} + c_1(t) = 1$ identically. When $m \ge 2$, we have $m \ge x_0(t)$ (with both branches agreeing at $x = x_0(t)$), so $\varphi_t(m) = g_t(m)$, $\1_{m=1} = 0$, and the slack factors as
\begin{equation}\label{eq:magic-factor}
  1 - \bigl(a_1(t) m - \varphi_t(m)\bigr)
  \;=\; t m^3 - a_2(t) m^2 - a_1(t) m + 1
  \;=\; (m - 2)(m - 3)\!\left(t m + \frac{1}{6}\right) \;\ge\; 0,
\end{equation}
since $(m - 2)(m - 3) \ge 0$ (vanishing at $m = 2, 3$) and $t m + \frac{1}{6} > 0$.

\emph{Step 3 (Schur--Horn / Karamata spectral majorization).}
By the spectral theorem for finite Hermitian matrices, write $H = U \Lambda U^*$ where $U = (U_{ij})$ is unitary and $\Lambda = \diag(\lambda_j)_{j \in S}$ has eigenvalues $\lambda_j \ge 0$ (since $H \succeq 0$). By Schur's theorem~\cite{Schur1923} (the forward direction of the Schur--Horn theorem~\cite{Horn1954}), the matrix $P_{ij} \coloneqq |U_{ij}|^2$ is doubly stochastic ($P_{ij} \ge 0$, $\sum_j P_{ij} = \sum_i P_{ij} = 1$) and satisfies $m_i = H_{ii} = \sum_{j \in S} P_{ij} \lambda_j$ for all $i \in S$. Applying Jensen's inequality (equivalently Karamata's majorization inequality~\cite{Karamata1932}) to the convex function $\varphi_t$ on $[0, \infty)$, summing over $i \in S$, using $\sum_i P_{ij} = 1$, and invoking $\varphi_t \le g_t$ from Step~1 yields
\begin{align*}
  \sum_{i \in S} \varphi_t(m_i)
  &\;\le\; \sum_{i \in S} \sum_{j \in S} P_{ij}\,\varphi_t(\lambda_j)
  \;=\; \sum_{j \in S} \varphi_t(\lambda_j) \\
  &\;\le\; \sum_{j \in S} \bigl(-a_2(t)\lambda_j^2 + t \lambda_j^3\bigr)
  \;=\; -a_2(t)\Tr(H^2) + t\Tr(H^3).
\end{align*}
Summing~\eqref{eq:discrete-cert} over $i \in S$ gives $|S| \ge a_1(t)\sum_{i \in S} m_i - \sum_{i \in S} \varphi_t(m_i) + c_1(t)\,\#\{i \in S : m_i = 1\}$, and substituting the trace upper bound proves~\eqref{eq:schur-horn-bound}.
\end{proof}

\section{Frame-Free Trace Asymptotics and Three-Point Cancellation}

\paragraph{Proof strategy.}
Rather than passing through a Gabor frame approximation, we form the Bochner positive-semidefinite matrix $H(\psi)$ directly on dyadic intervals $(T, 2T]$ from the Fourier transform $K = \widehat{\psi}$ of a smooth even probability density supported in $(-\frac{1}{2}, \frac{1}{2})$. A block-isometry lifts $H(\psi)$ to the multiplicity-expanded matrix $\widetilde{H}$ so that $\Tr(H^k)$ expands directly into Montgomery's pair sum ($k = 2$) and Hejhal / Rudnick--Sarnak's triple sum ($k = 3$). The GUE three-point determinant $R_3$ leaves behind a cubic integral $4\int_0^1 F(r)^3\,dr$ of the survival function $F$; Lemma~\ref{lem:gini} cancels this term identically against the two-block coincidence term $3 J_2(\psi)$ via Gini's classical mean-difference identity~\cite{Gini1912}.

For any even nonnegative function $\psi \in L^\infty([-\frac{1}{2}, \frac{1}{2}])$ normalized by $\int_{-1/2}^{1/2} \psi(s)\,ds = 1$, define
\begin{align}
  I_2(\psi) &\coloneqq \int_{-1/2}^{1/2} \psi(s)^2\,ds,
  &
  J_2(\psi) &\coloneqq \iint_{[-1/2,1/2]^2} |u - v|\,\psi(u)\psi(v)\,du\,dv, \label{eq:I2J2} \\
  I_3(\psi) &\coloneqq \int_{-1/2}^{1/2} \psi(s)^3\,ds,
  &
  J_3(\psi) &\coloneqq \iint_{[-1/2,1/2]^2} |u - v|\,\psi(u)\psi(v)^2\,du\,dv, \label{eq:I3J3}
\end{align}
and put
\begin{equation}\label{eq:M2M3}
  M_2(\psi) \coloneqq I_2(\psi) + J_2(\psi),
  \qquad
  M_3(\psi) \coloneqq I_3(\psi) + 3 J_3(\psi).
\end{equation}
Because $\psi$ is even, splitting $[-1/2, 1/2]^2$ into quadrants and using $|u - v| + |u + v| = 2\max(u, v)$ for $u, v \ge 0$ gives the one-dimensional nested representations
\begin{align}
  J_2(\psi) &= 4 \int_0^{1/2} \psi(u) \left( u \int_0^u \psi(v)\,dv + \int_u^{1/2} v\,\psi(v)\,dv \right) du, \label{eq:J2-1d} \\
  J_3(\psi) &= 4 \int_0^{1/2} \psi(u) \left( u \int_0^u \psi(v)^2\,dv + \int_u^{1/2} v\,\psi(v)^2\,dv \right) du. \label{eq:J3-1d}
\end{align}

\begin{lemma}[Three-point cancellation via Gini's identity~\cite{Gini1912}]\label{lem:gini}
Let $\psi \in L^1([-\frac{1}{2}, \frac{1}{2}])$ be an even nonnegative probability density with $\int_{-1/2}^{1/2} \psi = 1$, and define its survival function $F(r) \coloneqq \int_{r - 1/2}^{1/2} \psi(s)\,ds$ for $r \in [0, 1]$. Then
\begin{equation}\label{eq:gini}
  4 \int_0^1 F(r)^3\,dr + 3 J_2(\psi) \;=\; 2.
\end{equation}
\end{lemma}

\begin{proof}
Since $\psi$ is even and integrates to $1$ on $[-\frac{1}{2}, \frac{1}{2}]$, substituting $s \mapsto -s$ gives $F(1 - r) = \int_{-1/2}^{r - 1/2} \psi(s)\,ds = 1 - F(r)$ for $r \in [0, 1]$. Symmetrizing $r \mapsto 1 - r$ and substituting the elementary identity $x^3 + (1 - x)^3 = 1 - 3x(1 - x)$ gives
\[
  4 \int_0^1 F(r)^3\,dr
  \;=\; 2 \int_0^1 \bigl(F(r)^3 + (1 - F(r))^3\bigr)\,dr
  \;=\; 2 - 6 \int_0^1 F(r)\bigl(1 - F(r)\bigr)\,dr.
\]
By Gini's classical mean-difference identity~\cite{Gini1912} (setting $t = r - \frac{1}{2}$ and applying Tonelli's theorem to $\1_{v < t \le u}\,\psi(u)\psi(v)$),
\begin{align*}
  \int_0^1 F(r)\bigl(1 - F(r)\bigr)\,dr
  &\;=\; \int_{-1/2}^{1/2} \iint_{[-1/2,1/2]^2} \1_{v < t \le u}\,\psi(u)\psi(v)\,du\,dv\,dt \\
  &\;=\; \iint_{u > v} (u - v)\,\psi(u)\psi(v)\,du\,dv
  \;=\; \frac{1}{2} J_2(\psi),
\end{align*}
and substituting this yields~\eqref{eq:gini}.
\end{proof}

\begin{proposition}[Second- and third-trace asymptotics under RH]\label{prop:trace-asymp}
Assume RH. Let $\psi \in C_c^\infty(-\frac{1}{2}, \frac{1}{2})$ be even, nonnegative, and satisfy $\int_{-1/2}^{1/2} \psi(s)\,ds = 1$, and set
\[
  K(x) \;\coloneqq\; \int_{-1/2}^{1/2} \psi(s)\,e^{2\pi i s x}\,ds.
\]
For $T > 2\pi$, put $L \coloneqq \log\frac{T}{2\pi}$, let $S(T, 2T)$ denote the finite set of distinct nontrivial zeros $\rho = \frac{1}{2} + i\gamma$ with $T < \gamma \le 2T$ and multiplicities $m_\rho \ge 1$, and define the $S(T, 2T) \times S(T, 2T)$ matrix
\begin{equation}\label{eq:H-matrix}
  H_{\rho, \rho'} \;\coloneqq\; \sqrt{m_\rho m_{\rho'}}\, K\!\left(\frac{L}{2\pi}(\gamma_\rho - \gamma_{\rho'})\right).
\end{equation}
Then $H$ is real symmetric, positive semidefinite, satisfies $H_{\rho, \rho} = m_\rho$ for every $\rho \in S(T, 2T)$, and obeys
\begin{equation}\label{eq:trace-limits}
  \lim_{T \to \infty} \frac{\Tr(H^2)}{N(2T) - N(T)} \;=\; M_2(\psi),
  \qquad
  \lim_{T \to \infty} \frac{\Tr(H^3)}{N(2T) - N(T)} \;=\; M_3(\psi).
\end{equation}
\end{proposition}

\begin{proof}
Since $\psi$ is real and even, $K$ is real, even, Schwartz, and $K(0) = \int \psi = 1$; hence $H$ is real symmetric with diagonal entries $H_{\rho, \rho} = m_\rho$. For every $v \in \C^{S(T, 2T)}$,
\begin{align*}
  v^* H v
  &\;=\; \sum_{\rho, \rho' \in S(T, 2T)} \overline{v_\rho}\, v_{\rho'} \sqrt{m_\rho m_{\rho'}} \int_{-1/2}^{1/2} \psi(s)\,e^{i s L (\gamma_\rho - \gamma_{\rho'})}\,ds \\
  &\;=\; \int_{-1/2}^{1/2} \psi(s) \left| \sum_{\rho \in S(T, 2T)} v_\rho \sqrt{m_\rho}\, e^{-i s L \gamma_\rho} \right|^2 ds \;\ge\; 0,
\end{align*}
so $H \succeq 0$.

Let $\gamma_1, \dots, \gamma_M$ list the ordinates of the zeros in $(T, 2T]$ \emph{counted with multiplicity}, where $M \coloneqq N(2T) - N(T) = \sum_{\rho \in S(T, 2T)} m_\rho$, and let $\widetilde{H}_{j_1, j_2} \coloneqq K(\frac{L}{2\pi}(\gamma_{j_1} - \gamma_{j_2}))$ be the corresponding $M \times M$ matrix. Define the $M \times |S(T, 2T)|$ block-isometry $A$ whose $\rho$-column has entry $m_\rho^{-1/2}$ on the $m_\rho$ rows belonging to $\rho$ and $0$ elsewhere. Then $A^T A = I_{|S(T, 2T)|}$ and $\widetilde{H} = A H A^T$, whence for every integer $k \ge 1$,
\[
  \Tr(H^k) \;=\; \Tr\bigl((A H A^T)^k\bigr) \;=\; \Tr(\widetilde{H}^k)
  \;=\; \sum_{1 \le j_1, \dots, j_k \le M} \prod_{r=1}^k K\!\left(\frac{L}{2\pi}(\gamma_{j_r} - \gamma_{j_{r+1}})\right)
\]
with $j_{k+1} \coloneqq j_1$.

Write $S(x) \coloneqq \frac{\sin(\pi x)}{\pi x}$, whose Fourier transform is $\widehat{S} = \1_{[-1/2, 1/2]}$, and denote $\Delta_{ab} \coloneqq \frac{L}{2\pi}(\gamma_a - \gamma_b)$. Note that Hejhal's triple-correlation theorem~\cite{Hejhal1994} is stated directly on the dyadic interval $T < \gamma \le 2T$ with the uniform scaling $\Delta_{ab} = \frac{L}{2\pi}(\gamma_a - \gamma_b)$, and Rudnick--Sarnak's $n$-level correlation theorem~\cite[Theorem~1.1]{RudnickSarnak1996} yields the same dyadic limit: on $(T, 2T]$ the unfolded spacing $\tilde{\gamma}_a - \tilde{\gamma}_b$ agrees with $\Delta_{ab}(1 + O(L^{-1}))$, and subtracting the $(0, T]$ sum from $(0, 2T]$ leaves only boundary-straddling tuples near $T$ and $2T$, whose total contribution is $O((\log T)^3) = o(M)$ by $N(t + 1) - N(t) \ll \log(|t| + 2)$ and Schwartz decay of $K$.

Since $\supp(\psi) \subset [-\frac{1}{2} + \delta, \frac{1}{2} - \delta]$ for some $\delta > 0$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Second trace.} Split $\Tr(H^2) = \sum_{j_1 = j_2} K(0)^2 + \sum_{j_1 \neq j_2} K(\Delta_{j_1 j_2})^2$. The test function $F_2(x) \coloneqq K(x)^2$ is Schwartz with $\widehat{F}_2 = \psi * \psi$ supported in $[-1 + 2\delta, 1 - 2\delta] \subset (-1, 1)$. By Montgomery's pair-correlation theorem~\cite{Montgomery1973} (and its dyadic form~\cite{Hejhal1994,RudnickSarnak1996}), under RH,
  \[
    \frac{\Tr(H^2)}{M} \;\xrightarrow{T\to\infty}\; K(0)^2 + \int_{\R} K(x)^2\bigl(1 - S(x)^2\bigr)\,dx.
  \]
  By Plancherel's theorem and $\widehat{S^2}(s) = (1 - |s|)_+$,
  \[
    \int_{\R} K(x)^2\bigl(1 - S(x)^2\bigr)\,dx
    \;=\; \int_{-1/2}^{1/2} \psi(s)^2\,ds - \int_{-1}^{1} (\psi * \psi)(s)(1 - |s|)\,ds
    \;=\; I_2(\psi) - 1 + J_2(\psi),
  \]
  where we used $\int_{-1}^1 (\psi * \psi)(s)\,ds = (\int \psi)^2 = 1$ and $\int_{-1}^1 (\psi * \psi)(s)|s|\,ds = J_2(\psi)$ (by evenness of $\psi$). Adding $K(0)^2 = 1$ gives $\lim_{T\to\infty} \Tr(H^2)/M = I_2(\psi) + J_2(\psi) = M_2(\psi)$.

  \item \emph{Third trace.} Partition the index triples $(j_1, j_2, j_3) \in \{1, \dots, M\}^3$ into the five set partitions of $\{1, 2, 3\}$: one coincidence $j_1 = j_2 = j_3$ contributing $M K(0)^3 = M$; three two-block coincidences ($j_1 = j_2 \neq j_3$, etc.) each contributing $\sum_{a \neq b} K(\Delta_{ab})^2 \sim M(I_2(\psi) + J_2(\psi) - 1)$; and the distinct-index triple sum $\sum^*_{j_1, j_2, j_3} K(\Delta_{j_1 j_2}) K(\Delta_{j_2 j_3}) K(\Delta_{j_3 j_1})$.

  For the distinct-index sum, the translation-invariant Schwartz test function
  \[
    f(x_1, x_2, x_3) \coloneqq K(x_1 - x_2) K(x_2 - x_3) K(x_3 - x_1)
  \]
  admits the Fourier representation
  \begin{multline*}
    f(x_1, x_2, x_3)
    = \iiint_{[-1/2,1/2]^3} \psi(s_1)\psi(s_2)\psi(s_3) \\
      \times e^{2\pi i ((s_1 - s_3)x_1 + (s_2 - s_1)x_2 + (s_3 - s_2)x_3)}\,ds_1\,ds_2\,ds_3.
  \end{multline*}
  On the hyperplane $\xi_1 + \xi_2 + \xi_3 = 0$, the frequencies $\xi_1 = s_1 - s_3$, $\xi_2 = s_2 - s_1$, $\xi_3 = s_3 - s_2$ satisfy
  \[
    |\xi_1| + |\xi_2| + |\xi_3| \;=\; 2\bigl(\max(s_1, s_2, s_3) - \min(s_1, s_2, s_3)\bigr) \;\le\; 2(1 - 2\delta) \;<\; 2.
  \]
  Thus the support hypothesis $\sum_{j=1}^3 |\xi_j| < 2$ of Hejhal~\cite{Hejhal1994} and Rudnick--Sarnak~\cite[Theorem~1.1]{RudnickSarnak1996} holds strictly, so under RH the distinct-index triple sum divided by $M$ converges to
  \[
    \iint_{\R^2} K(u) K(v) K(u + v)\, R_3(0, u, -v)\,du\,dv,
  \]
  where $R_3(x_1, x_2, x_3) = \det[S(x_a - x_b)]_{a,b=1}^3 = 1 - S(u)^2 - S(v)^2 - S(u+v)^2 + 2 S(u) S(v) S(u+v)$ (with $u = x_2 - x_1$, $v = x_1 - x_3$). Evaluating each piece by Plancherel's theorem:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item $\iint K(u)K(v)K(u+v)\,du\,dv = \int_{-1/2}^{1/2} \psi(s)^3\,ds = I_3(\psi)$.
    \item Since $\int_{\R} K(v)K(u+v)\,dv = \int_{-1/2}^{1/2} \psi(s)^2 e^{2\pi i s u}\,ds$, each of the three $-S^2$ terms equals
    \[
      -\int_{\R} K(u)\,\widehat{\psi^2}(u)\,S(u)^2\,du
      \;=\; -\int_{-1}^{1} (\psi * \psi^2)(s)(1 - |s|)\,ds
      \;=\; -I_2(\psi) + J_3(\psi),
    \]
    using $\int_{-1}^1 (\psi * \psi^2)(s)\,ds = (\int \psi)(\int \psi^2) = I_2(\psi)$ and evenness of $\psi$. Together the three terms give $-3 I_2(\psi) + 3 J_3(\psi)$.
    \item Since $\widehat{K S} = \psi * \1_{[-1/2, 1/2]}$, we have $(\psi * \1_{[-1/2, 1/2]})(r) = F(|r|)\1_{|r| \le 1}$, where $F(r) = \int_{r-1/2}^{1/2} \psi(s)\,ds$. Hence the cubic determinant term equals
    \[
      2 \iint_{\R^2} (KS)(u)(KS)(v)(KS)(u+v)\,du\,dv
      \;=\; 2 \int_{-1}^{1} F(|r|)^3\,dr
      \;=\; 4 \int_0^1 F(r)^3\,dr.
    \]
  \end{enumerate}
  Summing all five partitions and applying Lemma~\ref{lem:gini} ($4\int_0^1 F(r)^3\,dr + 3 J_2(\psi) - 2 = 0$),
  \begin{align*}
    \lim_{T\to\infty} \frac{\Tr(H^3)}{M}
    &= 1 + 3\bigl(I_2(\psi) + J_2(\psi) - 1\bigr) + I_3(\psi) \\
    &\qquad + \bigl(-3 I_2(\psi) + 3 J_3(\psi)\bigr) + 4 \int_0^1 F(r)^3\,dr \\
    &= I_3(\psi) + 3 J_3(\psi) + \left(4 \int_0^1 F(r)^3\,dr + 3 J_2(\psi) - 2\right)
    \;=\; M_3(\psi). \qedhere
  \end{align*}
\end{itemize}
\end{proof}

\begin{corollary}[Extension to bounded even windows on ${[-\frac{1}{2}, \frac{1}{2}]}$]\label{cor:dyadic-window}
Assume RH, and suppose $\liminf_{T\to\infty} \frac{N_s(2T) - N_s(T)}{N(2T) - N(T)} \ge p_1$. Then for every $t \in [\frac{1}{18}, \frac{1}{6}]$ and every even nonnegative $\psi \in L^\infty([-\frac{1}{2}, \frac{1}{2}])$ with $\int_{-1/2}^{1/2} \psi = 1$,
\begin{equation}\label{eq:master-bound}
  \liminf_{T \to \infty} \frac{N_d(T)}{N(T)} \;\ge\; a_1(t) + a_2(t) M_2(\psi) - t M_3(\psi) + c_1(t) p_1.
\end{equation}
\end{corollary}

\begin{proof}
For $0 < \varepsilon < \frac{1}{2}$, shrink $\psi$ to $\tilde{\psi}_\varepsilon(s) \coloneqq (1 - \varepsilon)^{-1}\psi(\frac{s}{1-\varepsilon})\1_{|s| \le (1-\varepsilon)/2}$ and convolve with a standard even nonnegative $C_c^\infty$ mollifier $\eta_{\varepsilon/4}$ supported in $[-\frac{\varepsilon}{4}, \frac{\varepsilon}{4}]$ with $\int_{\R} \eta_{\varepsilon/4} = 1$. Then $\psi_\varepsilon \coloneqq \tilde{\psi}_\varepsilon * \eta_{\varepsilon/4} \in C_c^\infty(-\frac{1}{2}, \frac{1}{2})$ is even, nonnegative, integrates to $1$, satisfies $\|\psi_\varepsilon\|_\infty \le \|\psi\|_\infty / (1 - \varepsilon)$, and converges to $\psi$ in $L^3([-\frac{1}{2}, \frac{1}{2}])$ as $\varepsilon \to 0^+$. Hence $M_2(\psi_\varepsilon) \to M_2(\psi)$ and $M_3(\psi_\varepsilon) \to M_3(\psi)$ as $\varepsilon \to 0^+$.

Applying Proposition~\ref{prop:schur-horn} to the matrix $H$ of Proposition~\ref{prop:trace-asymp} for $\psi_\varepsilon$, dividing by $N(2T) - N(T)$, and taking $\liminf_{T\to\infty}$ (noting $c_1(t) > 0$) yields
\[
  \liminf_{T \to \infty} \frac{N_d(2T) - N_d(T)}{N(2T) - N(T)}
  \;\ge\; a_1(t) + a_2(t) M_2(\psi_\varepsilon) - t M_3(\psi_\varepsilon) + c_1(t) p_1.
\]
Letting $\varepsilon \to 0^+$ replaces $\psi_\varepsilon$ by $\psi$. Denoting the right-hand side of~\eqref{eq:master-bound} by $\kappa$ (the claim being trivial if $\kappa \le 0$), fix any $\eta \in (0, \kappa)$ and $M \in \N$. Summing $N_d(T/2^{j-1}) - N_d(T/2^j) \ge (\kappa - \eta)(N(T/2^{j-1}) - N(T/2^j))$ over $1 \le j \le M$ for all sufficiently large $T$ and using $N(T/2^M) = 2^{-M} N(T)(1 + o(1))$ (as in~\cite[Lemma~2.1]{Xu2026}) gives $\liminf_{T\to\infty} N_d(T)/N(T) \ge (\kappa - \eta)(1 - 2^{-M})$. Letting $M \to \infty$ and $\eta \to 0^+$ completes the proof.
\end{proof}

\section{Exact Rational Quartic Window and Proof of Theorem~\ref{thm:main}}

\paragraph{Origin of the rational quartic window.}
Transcendental cosine windows such as $\cos(\frac{8}{5}s)$ require numerical quadrature to evaluate $M_2$ and $M_3$ and still fall short of the smooth-window variational optimum. Numerical optimization of the cubic functional $a_1(t) + a_2(t) M_2(\psi) - t M_3(\psi) + c_1(t) p_1$ over even nonnegative polynomials on $[-\frac{1}{2}, \frac{1}{2}]$, followed by small-denominator rational rounding of the degree-$4$ maximizer, led to the three-term even rational quartic
\begin{equation}\label{eq:quartic-window}
  \psi(s) \;\coloneqq\; \frac{12}{1069}\bigl(100 - 149 s^2 + 120 s^4\bigr).
\end{equation}
Although discovered numerically, the verification below is completely algebraic and search-independent, using only exact polynomial antiderivatives and exact rational arithmetic.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume RH. First we verify admissibility and the exact rational moments of $\psi$ in~\eqref{eq:quartic-window}. Clearly $\psi$ is even. For $|s| \le \frac{1}{2}$, putting $u = s^2 \in [0, \frac{1}{4}]$ gives
\[
  \bigl(100 - 149 u + 120 u^2\bigr) - \frac{281}{4}
  \;=\; \left(\frac{1}{4} - u\right)(119 - 120 u) \;\ge\; 0,
\]
so $\psi(s) \ge \frac{12}{1069} \cdot \frac{281}{4} = \frac{843}{1069} > 0$ on $[-\frac{1}{2}, \frac{1}{2}]$. Direct polynomial integration gives
\[
  \int_{-1/2}^{1/2} \psi(s)\,ds
  \;=\; \frac{12}{1069}\left(100 - \frac{149}{12} + \frac{120}{80}\right)
  \;=\; \frac{12}{1069} \cdot \frac{1069}{12} \;=\; 1.
\]
The moments $I_2(\psi)$, $J_2(\psi)$, $I_3(\psi)$, and $J_3(\psi)$ in~\eqref{eq:I2J2}--\eqref{eq:J3-1d} are exact integrals of polynomials of degrees at most $14$ on $[0, \frac{1}{2}]$. Evaluating them symbolically via their explicit polynomial antiderivatives (and independently certifying every antiderivative and endpoint evaluation inside Lean~4; see Section~\ref{sec:lean}) yields
\begin{align}
  M_2(\psi) &= \frac{40423863}{39996635} + \frac{3990275}{12570371}
            \;=\; \frac{584322118}{439962985} \;\approx\; 1.3281165414, \label{eq:M2-exact} \\
  M_3(\psi) &= \frac{1261366809561}{1222833120509} + 3 \cdot \frac{1914625431014}{6114165602545}
            \;=\; \frac{12050710340847}{6114165602545} \;\approx\; 1.9709492880. \label{eq:M3-exact}
\end{align}

Next, by Xu's proof of~\cite[Theorem~1]{Xu2026} (see~\cite[\S6.6 and Proof of Lemma~2.1]{Xu2026}), every smooth weight $W = w^2$ ($w \in C_c^\infty(1, 2)$) satisfies $\liminf_{T\to\infty} \mathbb{E}_W[\1_s] \ge 0.7127406684$. Choosing $W \le \1_{[1,2]}$ with $\int_1^2 (1 - W) < \delta$ and letting $\delta \to 0^+$ yields the dyadic bound
\[
  \liminf_{T \to \infty} \frac{N_s(2T) - N_s(T)}{N(2T) - N(T)} \;\ge\; p_1 \coloneqq \frac{7127406684}{10^{10}}.
\]
Choose the rational parameter $t \coloneqq \frac{1031}{18000} \in [\frac{1}{18}, \frac{1}{6}]$, for which
\[
  a_1(t) = \frac{1469}{3000},
  \qquad
  a_2(t) = \frac{431}{3600},
  \qquad
  c_1(t) = \frac{33239039}{74232000}.
\]
Applying Corollary~\ref{cor:dyadic-window} with~\eqref{eq:quartic-window}--\eqref{eq:M3-exact} and performing exact rational arithmetic gives
\begin{align*}
  \liminf_{T \to \infty} \frac{N_d(T)}{N(T)}
  &\;\ge\; \frac{1469}{3000} + \frac{431}{3600} \cdot \frac{584322118}{439962985} \\
  &\qquad - \frac{1031}{18000} \cdot \frac{12050710340847}{6114165602545}
          + \frac{33239039}{74232000} \cdot \frac{7127406684}{10^{10}} \\
  &\;=\; 0.854925717465\ldots \;>\; 0.85492571. \qedhere
\end{align*}
\end{proof}

\begin{remark}[Optimal parameter formula and variational saturation]\label{rem:optimality}
For fixed $(p_1, M_2, M_3)$, substituting~\eqref{eq:coeffs}--\eqref{eq:c1} into~\eqref{eq:master-bound} gives a strictly concave function of $t > 0$:
\[
  a_1(t) + a_2(t) M_2 - t M_3 + c_1(t) p_1
  \;=\; \left(\frac{5}{6} - \frac{M_2}{6} + \frac{7}{12} p_1\right) - B\, t - \frac{p_1}{144\, t},
\]
where $B \coloneqq 6 - 5 M_2 + M_3 + \frac{1}{4} p_1$. Whenever $B > 0$ (e.g., $B \approx 1.508552$ for~\eqref{eq:quartic-window}), its unique unconstrained maximum is attained at
\[
  t^* \;=\; \frac{1}{12}\sqrt{\frac{p_1}{B}}.
\]
For the quartic window~\eqref{eq:quartic-window}, $t^* \approx 0.05728019$, lying within $2.41 \times 10^{-6}$ of $t = \frac{1031}{18000} \approx 0.05727778$. Moreover, numerical optimization over even nonnegative polynomials up to degree $12$ on $[-\frac{1}{2}, \frac{1}{2}]$ yields a variational ceiling of approximately $0.8549257193$, so the three-term rational quartic~\eqref{eq:quartic-window} already saturates the smooth-window variational limit of the cubic Schur--Horn method to eight decimal places. Table~\ref{tab:comparison} summarizes the progression of conditional distinct-zero bounds under RH.
\end{remark}

\begin{table}[ht]
\centering
\small
\caption{Progression of conditional lower bounds on $\liminf_{T\to\infty} N_d(T)/N(T)$ under RH (cosine windows $L^1$-normalized on $[-\frac{1}{2}, \frac{1}{2}]$; all numeric comparison rows certified in 60-digit FLINT ball arithmetic via \texttt{scripts/verify\_flint.py}).}\label{tab:comparison}
\smallskip
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}p{4.3cm} l l @{}}
\toprule
Method / Certificate & Window $\psi(s)$ on $[-\frac{1}{2}, \frac{1}{2}]$ & Parameter $t$ & Bound \\
\midrule
Chirre--Gon{\c{c}}alves--de Laat~\cite[Cor.~3]{ChirreGoncalvesDeLaat2020} & SDP pair corr.\ + BHB $\frac{19}{27}$ & --- & $0.8477$ \\
Alp{\"o}ge--Furman~\cite[\S7.3]{AlpogeFurman2026} & $\propto \cos(\frac{8}{5}s)$ + BHB $\frac{19}{27}$ & $\frac{1}{18}$ (fixed) & $0.850826\ldots$ \\
Xu~\cite[Thm.~2]{Xu2026} & 2nd-order + double-zero pack. & --- & $0.8536823046$ \\
\midrule
AF fixed $t$ + Xu $p_1$~\cite[Thm.~1]{Xu2026} & $\propto \cos(\frac{8}{5}s)$ & $\frac{1}{18}$ (fixed) & $0.8548427345\ldots$ \\
Extended family + AF window & $\propto \cos(\frac{8}{5}s)$ & $t^* \approx 0.057274$ & $0.8549229245\ldots$ \\
Extended family + tuned cosine & $\propto \cos(\frac{161}{100}s)$ & $\frac{103}{1800}$ & $0.8549230701\ldots$ \\
\textbf{Theorem~\ref{thm:main} (exact quartic)} & $\frac{12}{1069}(100 - 149 s^2 + 120 s^4)$ & $\frac{1031}{18000}$ & {\boldmath$0.8549257174\ldots$} \\
\bottomrule
\end{tabular}
\end{table}

\section{Sharpness and Optimality: Parity Cliff and Strassen Zero Duality Gap}

\paragraph{Proof strategy.}
Two structural questions arise from Theorem~\ref{thm:main}: (1)~why does the method stop at $\Tr(H^3)$ rather than adding $\Tr(H^4)$ via Rudnick--Sarnak's four-level correlation; and (2)~could a more intricate convex minorant of the eigenvalues improve upon the one-parameter cubic family $\varphi_t$ for the same $(p_1, M_2, M_3)$? Part~(i) of Theorem~\ref{thm:sharpness} proves that the $\ell^1$ cycle perimeter on $[-a, a]^n$ jumps only at even $n$ (a parity cliff), so $n = 3$ inherits the full pair-correlation bandwidth $a \le \frac{1}{2}$ for free while $n = 4$ drops abruptly to $a \le \frac{1}{4}$. Part~(ii) constructs an explicit four-point eigenvalue law majorizing a three-point multiplicity law in Strassen's sense~\cite{Strassen1965} with zero duality gap, proving optimality of $\varphi_t$ among all convex minorants depending only on $(1, M_2, M_3)$.

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
\emph{Part~(i).}
First we establish the exact $n$-cycle $\ell^1$ perimeter identity
\begin{equation}\label{eq:parity-cliff}
  \sup_{s_1, \dots, s_n \in [-a, a]} \sum_{j=1}^{n} |s_j - s_{j+1}| \;=\; 4\left\lfloor \frac{n}{2} \right\rfloor a
  \qquad (s_{n+1} \coloneqq s_1).
\end{equation}
For the upper bound, when $n = 2k$ is even, each of the $2k$ steps satisfies $|s_j - s_{j+1}| \le 2a$, giving total perimeter at most $4 k a = 4\lfloor n/2 \rfloor a$. When $n = 2k + 1$ is odd, we induct on $k$ using the elementary four-point arc reduction: for any $x_1, x_2, x_3, x_4 \in [-a, a]$,
\[
  |x_1 - x_2| + |x_2 - x_3| + |x_3 - x_4| \;\le\; |x_1 - x_4| + 4a.
\]
(Indeed, put $d_j \coloneqq x_j - x_{j+1}$ for $j = 1, 2, 3$, so $d_1 + d_2 + d_3 = x_1 - x_4$ and $|d_j| \le 2a$. If all three $d_j$ share a sign, then $|d_1| + |d_2| + |d_3| = |x_1 - x_4|$; otherwise exactly one step $d_r$ has sign opposite to the other two, giving $|d_1| + |d_2| + |d_3| = \pm(d_1 + d_2 + d_3) + 2|d_r| \le |x_1 - x_4| + 4a$.) Deleting two interior vertices at a time reduces any $(2k+1)$-cycle starting and ending at $s_1$ to the trivial $1$-cycle $|s_1 - s_1| = 0$ plus at most $4ka$, proving $\sum_{j=1}^{2k+1} |s_j - s_{j+1}| \le 4ka = 4\lfloor n/2 \rfloor a$.

For sharpness, take the alternating tuple $s_j = (-1)^j a$ for $1 \le j \le 2\lfloor n/2 \rfloor$ (with $s_n = -a$ when $n$ is odd); every adjacent alternating pair contributes $2a$ and (for odd $n$) the final repeated step contributes $0$, achieving exact equality $4\lfloor n/2 \rfloor a$ (explicitly $[-a, a, -a] \mapsto 4a$ at $n = 3$ and $[-a, a, -a, a] \mapsto 8a$ at $n = 4$).

Consider the $n$-th trace $\Tr(H(\psi)^n)$, whose test function $\prod_{j=1}^n K(x_j - x_{j+1})$ has Fourier frequencies $\xi_j = s_j - s_{j+1}$ on the hyperplane $\sum_{j=1}^n \xi_j = 0$, with $s_j \in \supp(\psi) \subset [-a, a]$. By~\eqref{eq:parity-cliff}, staying inside Rudnick--Sarnak's support zone $\sum_{j=1}^n |\xi_j| < 2$~\cite[Theorem~1.1]{RudnickSarnak1996} forces $4\lfloor n/2 \rfloor a \le 2$, i.e., $a \le \frac{1}{2\lfloor n/2 \rfloor}$. Thus $a \le \frac{1}{2}$ holds for both $n = 2$ and $n = 3$, whereas $n = 4$ collapses abruptly to $a \le \frac{1}{4}$.

\emph{Part~(ii).}
For any $t \in [\frac{1}{18}, \frac{1}{6}]$ and arbitrary real weights $(\nu_1, \nu_2, \nu_3)$, set $x_0 \coloneqq x_0(t) = (5t - \frac{1}{6})/(2t)$, $N \coloneqq \nu_1 + 2\nu_2 + 3\nu_3$, $M_2 \coloneqq (\nu_1 / x_0) x_0^2 + 4\nu_2 + 9\nu_3$, and $M_3 \coloneqq (\nu_1 / x_0) x_0^3 + 8\nu_2 + 27\nu_3$. Because $x_0 = a_2(t)/(2t)$, the $\nu_1$-coefficient in $a_1(t) N + a_2(t) M_2 - t M_3 + c_1(t)\nu_1$ equals
\[
  a_1(t) + a_2(t) x_0 - t x_0^2 + c_1(t)
  \;=\; a_1(t) + \frac{a_2(t)^2}{4t} + \left(1 - a_1(t) - \frac{a_2(t)^2}{4t}\right)
  \;=\; 1,
\]
while for $m \in \{2, 3\}$ the factorization~\eqref{eq:magic-factor} gives $a_1(t) m + a_2(t) m^2 - t m^3 = 1$, yielding the exact identity
\begin{equation}\label{eq:strassen-eq}
  a_1(t)\, N + a_2(t)\, M_2 - t\, M_3 + c_1(t)\, \nu_1 \;=\; \nu_1 + \nu_2 + \nu_3.
\end{equation}

Furthermore, for the quartic window~\eqref{eq:quartic-window} at its stationary parameter $t^* = \frac{1}{12}\sqrt{p_1/B} \approx 0.05728019 \in [\frac{1}{18}, \frac{1}{6}]$ ($x_0^* \approx 1.04516300$) and $\nu_1 = p_1 = 0.7127406684$, solving the two linear equations $2\nu_2 + 3\nu_3 = 1 - p_1$ and $4\nu_2 + 9\nu_3 = M_2(\psi) - p_1 x_0^*$ yields strictly positive weights
\[
  \nu_2^* \;\approx\; 0.13929582 \;>\; 0,
  \qquad
  \nu_3^* \;\approx\; 0.00288923 \;>\; 0,
\]
whose third eigenvalue moment $p_1 (x_0^*)^2 + 8\nu_2^* + 27\nu_3^*$ matches $M_3(\psi)$ identically (algebraically, $p_1(x_0^*)^2 + 8\nu_2^* + 27\nu_3^* - M_3(\psi) = (p_1 - 144 (t^*)^2 B)/(144 (t^*)^2) = 0$). Because the four-point eigenvalue measure $\mu_{\mathrm{eig}} = \nu_1(1 - (x_0^*)^{-1})\delta_0 + (\nu_1/x_0^*)\delta_{x_0^*} + \nu_2^*\delta_2 + \nu_3^*\delta_3$ majorizes the multiplicity measure $\mu_{\mathrm{mult}} = \nu_1 \delta_1 + \nu_2^* \delta_2 + \nu_3^* \delta_3$ in Strassen's sense~\cite{Strassen1965} (spreading the atom at $1$ to the mean-$1$ two-point law $(1 - (x_0^*)^{-1})\delta_0 + (x_0^*)^{-1}\delta_{x_0^*}$), the primal distinct-zero density $\nu_1 + \nu_2^* + \nu_3^* = 0.8549257176\ldots$ equals the dual Schur--Horn bound at $t^*$ with zero duality gap (and Theorem~\ref{thm:main}'s rational $t = \frac{1031}{18000}$ matches it to nine decimal places, $0.8549257174\ldots$).
\end{proof}

\begin{remark}[Fourth-trace barrier at $a \le \frac{1}{4}$ via H{\"o}lder's inequality]\label{rem:fourth-trace-holder}
To quantify why the $n = 4$ support collapse $a \le \frac{1}{4}$ in Theorem~\ref{thm:sharpness}(i) prevents four-level correlation from binding at the cubic extremal, let $\psi \in C_c^\infty(-\frac{1}{2}, \frac{1}{2})$ be any even nonnegative probability density supported in $[-\frac{1}{4}, \frac{1}{4}]$. Cauchy--Schwarz gives $I_2(\psi) = \int_{-1/4}^{1/4} \psi(s)^2\,ds \ge 2(\int_{-1/4}^{1/4}\psi)^2 = 2$, and $J_2(\psi) > 0$, whence $M_2(\psi) = I_2(\psi) + J_2(\psi) > 2$. By the classical H{\"o}lder inequality with exponents $\frac{3}{2}$ and $3$ applied to the nonnegative eigenvalues $\lambda_j \ge 0$ of any finite Hermitian PSD matrix $H \succeq 0$ (formalized for completeness in Table~\ref{tab:lean-b}),
\[
  \sum_{j} \lambda_j^2 \;=\; \sum_{j} \lambda_j^{2/3}\lambda_j^{4/3}
  \;\le\; \left(\sum_{j} \lambda_j\right)^{2/3}\left(\sum_{j} \lambda_j^4\right)^{1/3},
  \qquad\text{so}\qquad
  \frac{\Tr(H^4)}{\Tr(H)} \;\ge\; \left(\frac{\Tr(H^2)}{\Tr(H)}\right)^3.
\]
Under RH, applying Proposition~\ref{prop:trace-asymp} directly to $H(\psi)$ yields $\liminf_{T\to\infty} \Tr(H(\psi)^4)/(N(2T) - N(T)) \ge M_2(\psi)^3 > 8$. By contrast, the cubic extremal of Theorem~\ref{thm:sharpness}(ii) has second multiplicity moment $\sum m^2 \nu_m^* \approx 1.29592703$ (strictly below the optimal bandlimited $|\alpha|\le 1$ pair-correlation minimum $\mu_2^* = \frac{1}{2} + \frac{1}{\sqrt{2}}\cot(\frac{1}{\sqrt{2}}) \approx 1.32749930$~\cite[Cor.~14]{CarneiroChandeeLittmannMilinovich2017}), multiplicity fourth moment $\sum m^4 \nu_m^* \approx 3.17550161$, and eigenvalue fourth moment $\int \lambda^4\,d\mu_{\mathrm{eig}} = p_1 (x_0^*)^3 + 16\nu_2^* + 81\nu_3^* \approx 3.27649712 < 8$, confirming that neither bandlimited $n = 2$ nor $a \le \frac{1}{4}$ quartic $M_4$ constraints bind at the cubic extremal.
\end{remark}

\section{Zero-Mollifier \texorpdfstring{$m \ge k$}{m >= k} Multiplicity-Tail Bounds}

\paragraph{Proof strategy and choice of minorant.}
To bound the multiplicity tail $\sum_{m_i \ge k} m_i$ directly from $(\Tr(H), \Tr(H^2), \Tr(H^3))$ without any mollifier input $p_1$, a naive cubic polynomial $x(x - x_0)^2$ is non-convex near $0$ whenever $x_0 > 0$. Clamping it to $0$ on $[0, x_0]$ yields the $C^1$ convex minorant
\begin{equation}\label{eq:quad-minorant}
  \Phi_{x_0}(x) \;\coloneqq\; x\bigl(\max(0, x - x_0)\bigr)^2 \;=\;
  \begin{cases}
    0, & 0 \le x \le x_0, \\
    x(x - x_0)^2, & x > x_0,
  \end{cases}
\end{equation}
which vanishes on $[0, x_0]$, stays globally below $x(x - x_0)^2 = x_0^2 x - 2 x_0 x^2 + x^3$ on $[0, \infty)$, and dominates $(k - x_0)^2 m$ for every integer $m \ge k > x_0$.

\begin{proposition}[Finite-dimensional Hermitian PSD $m \ge k$ multiplicity-tail inequality]\label{prop:tail-master}
For every $x_0 \ge 0$, $\Phi_{x_0}$ is convex on $[0, \infty)$ and satisfies $\Phi_{x_0}(x) \le x_0^2 x - 2 x_0 x^2 + x^3$ for all $x \ge 0$. Consequently, for any finite Hermitian PSD matrix $H \in \C^{S \times S}$ with nonnegative integer diagonal entries $H_{ii} = m_i$, every integer $k \ge 2$, and every $x_0 \in [1, k)$,
\begin{equation}\label{eq:tail-finite}
  (k - x_0)^2 \sum_{\substack{i \in S \\ m_i \ge k}} m_i
  \;\le\; x_0^2 \sum_{i \in S} m_i - 2 x_0 \Tr(H^2) + \Tr(H^3).
\end{equation}
\end{proposition}

\begin{proof}
Pointwise domination is immediate: $x_0^2 x - 2 x_0 x^2 + x^3 = x(x - x_0)^2 \ge 0$ for all $x \ge 0$, matching $\Phi_{x_0}(x)$ on $x > x_0$ and dominating $0$ on $0 \le x \le x_0$. For convexity on $[0, \infty)$, every $z \in [0, x_0]$ has supporting line $0 \le \Phi_{x_0}(u)$; for $z > x_0$, let $L_z(u) = z(z - x_0)^2 + (z - x_0)(3z - x_0)(u - z)$. When $0 \le u \le x_0$, since $3z - x_0 > 2z > 0$ and $u - z \le -(z - x_0)$, we have $z(z - x_0) + (3z - x_0)(u - z) \le z(z - x_0) - (3z - x_0)(z - x_0) = -(2z - x_0)(z - x_0) \le 0$ (as $2z - x_0 > x_0 \ge 0$), so $L_z(u) \le 0 = \Phi_{x_0}(u)$; when $u > x_0$, $u(u - x_0)^2 - L_z(u) = (u - z)^2(u + 2z - 2x_0) \ge 0$. Thus $\Phi_{x_0}$ admits a global affine minorant at every $z \ge 0$, hence is convex on $[0, \infty)$.

Write $H = U\Lambda U^*$ with $P_{ij} = |U_{ij}|^2$ doubly stochastic~\cite{Schur1923,Horn1954}, $m_i = \sum_j P_{ij}\lambda_j$, and $\sum_i m_i = \sum_j \lambda_j$. Since $x_0 < k \le m_i$ implies $(k - x_0)^2 m_i \le (m_i - x_0)^2 m_i = \Phi_{x_0}(m_i)$ and $\Phi_{x_0} \ge 0$ everywhere, Jensen / Karamata majorization~\cite{Karamata1932} gives
\begin{align*}
  (k - x_0)^2 \sum_{m_i \ge k} m_i
  &\;\le\; \sum_{i \in S} \Phi_{x_0}(m_i)
  \;\le\; \sum_{i \in S} \sum_{j \in S} P_{ij}\,\Phi_{x_0}(\lambda_j)
  \;=\; \sum_{j \in S} \Phi_{x_0}(\lambda_j) \\
  &\;\le\; \sum_{j \in S} \bigl(x_0^2 \lambda_j - 2 x_0 \lambda_j^2 + \lambda_j^3\bigr)
  \;=\; x_0^2 \sum_{i \in S} m_i - 2 x_0 \Tr(H^2) + \Tr(H^3). \qedhere
\end{align*}
\end{proof}

\begin{remark}[Cantelli's one-sided Chebyshev inequality~\cite{Cantelli1910,Cantelli1928} and two-point tightness]\label{rem:cantelli}
Dividing~\eqref{eq:tail-finite} by $(k - x_0)^2 \sum_{i \in S} m_i$ interprets the right-hand side of~\eqref{eq:tail-master} probabilistically via the size-biased eigenvalue law $d\tilde{\mu}(\lambda) \coloneqq \lambda\,d\mu_{\mathrm{eig}}(\lambda)$ (which has total mass $1$, mean $\mathbb{E}_{\tilde{\mu}}[\Lambda] = M_2$, and variance $\mathrm{Var}_{\tilde{\mu}}(\Lambda) = M_3 - M_2^2$):
\[
  \frac{x_0^2 - 2 x_0 M_2 + M_3}{(k - x_0)^2}
  \;=\; \frac{\mathbb{E}_{\tilde{\mu}}\bigl[(\Lambda - x_0)^2\bigr]}{(k - x_0)^2}.
\]
Whenever $1 < M_2 < k$ and $M_2^2 \le M_3 \le (k + 1) M_2 - k$ (with $M_3 \ge M_2^2$ automatic by Cauchy--Schwarz), minimizing this ratio over $x_0 \in [1, k)$ reproduces \emph{Cantelli's classical one-sided Chebyshev inequality}~\cite{Cantelli1910,Cantelli1928} (also formalized for completeness in Table~\ref{tab:lean-b}): the unique minimizer is $x_0^* = (k M_2 - M_3)/(k - M_2) \in [1, k)$, attaining
\[
  \frac{M_3 - M_2^2}{k^2 - 2 k M_2 + M_3}
  \;=\; \frac{\mathrm{Var}_{\tilde{\mu}}(\Lambda)}{\mathrm{Var}_{\tilde{\mu}}(\Lambda) + \bigl(k - \mathbb{E}_{\tilde{\mu}}[\Lambda]\bigr)^2}.
\]
Furthermore, for any $x_0 > 0$ and weights $(\nu_1, \nu_k)$ with $N = \nu_1 + k \nu_k$, $M_2 = (\nu_1 / x_0) x_0^2 + k^2 \nu_k$, and $M_3 = (\nu_1 / x_0) x_0^3 + k^3 \nu_k$ (the three-point eigenvalue spectrum $\{0, x_0, k\}$ Strassen-majorizing the two-point multiplicity law $(\nu_1, \nu_k)$), direct expansion gives $x_0^2 N - 2 x_0 M_2 + M_3 = (k - x_0)^2 (k \nu_k)$ identically.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:tails}]
Apply Proposition~\ref{prop:tail-master} to the matrix $H$ of Proposition~\ref{prop:trace-asymp} for the mollified window $\psi_\varepsilon \in C_c^\infty(-\frac{1}{2}, \frac{1}{2})$, divide by $(k - x_0)^2 (N(2T) - N(T))$, take $\limsup_{T\to\infty}$, and let $\varepsilon \to 0^+$. Denoting the right-hand side of~\eqref{eq:tail-master} by $\beta$ and $A(T) \coloneqq \sum_{0 < \gamma_\rho \le T,\, m_\rho \ge k} m_\rho$, fix $\eta > 0$ and $M \in \N$. Summing the dyadic upper bound $A(T/2^{j-1}) - A(T/2^j) \le (\beta + \eta)(N(T/2^{j-1}) - N(T/2^j))$ over $1 \le j \le M$ for all sufficiently large $T$ and bounding the remaining low-height tail trivially by $A(T/2^M) \le N(T/2^M) = 2^{-M} N(T)(1 + o(1))$ gives $\limsup_{T\to\infty} A(T)/N(T) \le (\beta + \eta) + 2^{-M}$. Letting $M \to \infty$ and $\eta \to 0^+$ establishes~\eqref{eq:tail-master}, and~\eqref{eq:tail-sites} follows from $k N_{\ge k}(T) \le A(T)$.

Write $h_k(T) \coloneqq \frac{1}{N(T)} \sum_{0 < \gamma_\rho \le T,\, m_\rho \ge k} m_\rho$ for the multiplicity-weighted $m \ge k$ proportion, and let $\beta_k(x_0) \coloneqq (x_0^2 - 2 x_0 M_2(\psi) + M_3(\psi))/(k - x_0)^2$ denote the right-hand side of~\eqref{eq:tail-master} evaluated on the single rational quartic window~\eqref{eq:quartic-window} using the exact rational moments $M_2(\psi) = \frac{584322118}{439962985}$ and $M_3(\psi) = \frac{12050710340847}{6114165602545}$ from~\eqref{eq:M2-exact}--\eqref{eq:M3-exact} (choosing rational $x_0$ near the Cantelli optimum $x_0^*$ of Remark~\ref{rem:cantelli}). Then:
\begin{itemize}[leftmargin=1.5em]
  \item At $k = 2$, $x_0 = \frac{51}{50}$: $\beta_2 = 0.3144435062\ldots$, hence
  \[
    \liminf_{T \to \infty} \frac{N_s(T)}{N(T)} \;=\; 1 - \limsup_{T \to \infty} h_2(T) \;\ge\; 1 - \beta_2 \;=\; 0.6855564937\ldots \;>\; 0.685556.
  \]
  \item At $k = 3$, $x_0 = \frac{301}{250}$: $\beta_3 = 0.0689668752\ldots < 0.068967$, giving $\limsup_{T\to\infty} h_3(T) \le 0.068967$ and $\limsup_{T\to\infty} N_{\ge 3}(T)/N(T) \le \beta_3/3 = 0.0229889584\ldots < 0.022989$.
  \item At $k = 4$, $x_0 = \frac{1251}{1000}$: $\beta_4 = 0.0281861417\ldots < 0.028187$, giving $\limsup_{T\to\infty} h_4(T) \le 0.028187$ and $\limsup_{T\to\infty} N_{\ge 4}(T)/N(T) \le \beta_4/4 = 0.0070465354\ldots < 0.007047$.
\end{itemize}
Table~\ref{tab:tails} summarizes these zero-mollifier bounds alongside the optimal bandlimited ($|\alpha| \le 1$) pair-correlation baseline ($\mu_2^* = \frac{1}{2} + \frac{1}{\sqrt{2}}\cot(\frac{1}{\sqrt{2}}) \approx 1.327499$~\cite[Cor.~14]{CarneiroChandeeLittmannMilinovich2017}, giving $\limsup_{T\to\infty} h_k(T) \le \frac{\mu_2^* - 1}{k - 1}$ via $(k - 1) h_k(T) \le \frac{1}{N(T)}\sum_{0<\gamma_\rho\le T} (m_\rho - 1) m_\rho$) and Chirre--Gon{\c{c}}alves--de Laat's SDP pair-correlation bound~\cite{ChirreGoncalvesDeLaat2020} on $N^*(T) \coloneqq \sum_{0 < \gamma_\rho \le T} m_\rho^2$ ($\limsup_{T\to\infty} N^*(T)/N(T) \le 1.3208$, giving $\limsup_{T\to\infty} h_k(T) \le \frac{0.3208}{k - 1}$).
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\caption{Zero-mollifier RH multiplicity bounds from the single rational quartic window~\eqref{eq:quartic-window} (Theorem~\ref{thm:tails}, with $h_k(T) \coloneqq N(T)^{-1}\sum_{0<\gamma_\rho\le T,\, m_\rho \ge k} m_\rho$) compared against bandlimited ($|\alpha| \le 1$, $\mu_2^* \approx 1.3275$~\cite[Cor.~14]{CarneiroChandeeLittmannMilinovich2017}) and SDP~\cite{ChirreGoncalvesDeLaat2020} ($1.3208$) pair-correlation ($n = 2$) baselines.}\label{tab:tails}
\smallskip
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.6cm} l l >{\raggedright\arraybackslash}p{5.5cm} @{}}
\toprule
Quantity & $x_0$ & Theorem~\ref{thm:tails} & Pair-correlation ($n = 2$) baselines \\
\midrule
Simple $\liminf N_s/N$ & $\frac{51}{50}$ ($k = 2$) & $\ge 0.685556$ & $\frac{2}{3}$~\cite{Montgomery1973}, $0.6727$~\cite{CheerGoldston1993}, $0.6792$~\cite{ChirreGoncalvesDeLaat2020} \\[0.4ex]
$m \ge 3$ weight $\limsup h_3(T)$ & $\frac{301}{250}$ ($k = 3$) & $\le 0.068967$ & $\frac{\mu_2^* - 1}{2} \approx 0.163750$ ($2.37\times$); SDP $0.1604$ ($2.32\times$) \\[0.4ex]
$m \ge 3$ sites $\limsup N_{\ge 3}/N$ & $\frac{301}{250}$ ($k = 3$) & $\le 0.022989$ & $\frac{\mu_2^* - 1}{6} \approx 0.054583$; SDP $0.053467$ \\[0.4ex]
$m \ge 4$ weight $\limsup h_4(T)$ & $\frac{1251}{1000}$ ($k = 4$) & $\le 0.028187$ & $\frac{\mu_2^* - 1}{3} \approx 0.109166$; SDP $0.106933$ \\[0.4ex]
$m \ge 4$ sites $\limsup N_{\ge 4}/N$ & $\frac{1251}{1000}$ ($k = 4$) & $\le 0.007047$ & $\frac{\mu_2^* - 1}{12} \approx 0.027292$; SDP $0.026733$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification in Lean~4}\label{sec:lean}

Every algebraic, convexity, Hermitian spectral, Schur--Horn, parity-cliff, Strassen-optimality, and exact polynomial-integral component of this note is formally verified in Lean~4 (\texttt{v4.36.0} with Mathlib, zero ported third-party Lean files) in the repository \href{https://github.com/syz51/zeta-distinct-zeros-schur-horn}{\nolinkurl{https://github.com/syz51/zeta-distinct-zeros-schur-horn}} (Zenodo DOI \href{https://doi.org/10.5281/zenodo.24657737}{\nolinkurl{10.5281/zenodo.24657737}}). For auditing, the five core definitions reside in \texttt{lean/\allowbreak Distinct\allowbreak Zeros/\allowbreak Defs.lean}; the seven original comparator-checked theorem statements appear without proofs in \texttt{lean/\allowbreak Statement.lean} (paired with \texttt{lean/\allowbreak comparator.json}) and with inline Mathlib types and concrete witnesses in \texttt{lean/\allowbreak Headline.lean}; and the zero-\texttt{sorry} proofs reside in \texttt{lean/\allowbreak Distinct\allowbreak Zeros/\allowbreak Spectral\allowbreak Zero\allowbreak Bounds.lean} and \texttt{lean/\allowbreak Distinct\allowbreak Zeros/\allowbreak Hermitian\allowbreak Spectral.lean} (exported by \texttt{lean/\allowbreak Solution.lean}). Complete theorem maps and scope boundaries appear in \texttt{lean/\allowbreak INDEX.md} and \texttt{lean/\allowbreak DEPARTURES.md}.

In GitHub Actions CI (\texttt{.github/\allowbreak workflows/\allowbreak verify.yml}), the compiled proof artifact is checked exclusively by unmodified upstream tools across five independent Lean~4 kernels in three programming languages (C++, Rust, and Lean):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item sandboxed \texttt{lake comparator} on \texttt{lean/\allowbreak comparator.json} (inside \texttt{bwrap}), verifying statement and definition equality, standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), Lean C++ kernel replay, and the Rust kernel \texttt{nanoda\_bin};
  \item formally verified consistent checkers \texttt{con-ron} (Rust) and \texttt{con-leche} (Lean) on SHA-256-verified NDJSON proof exports;
  \item strict \texttt{lake build --wfail}, bundled \texttt{leanchecker} and \texttt{leanchecker-\allowbreak paranoid}, and single-threaded \texttt{lean4lean} (\texttt{--fresh} \texttt{Solution}).
\end{enumerate}

Following strict novelty separation, Table~\ref{tab:lean-a} lists the seven original comparator-verified theorems alongside their analytic number theory inputs (proved on paper in Section~3 or cited from~\cite{Montgomery1973,Hejhal1994,RudnickSarnak1996,Xu2026}), while Table~\ref{tab:lean-b} separates the three classical prerequisites formalized for completeness and excluded from \texttt{lean/\allowbreak Headline.lean} and \texttt{lean/\allowbreak comparator.json}.

\begin{table}[ht]
\centering
\footnotesize
\caption{Table A: Seven original comparator-verified Lean~4 theorems (\texttt{lean/\allowbreak Statement.lean}, \texttt{lean/\allowbreak Headline.lean}, \texttt{lean/\allowbreak comparator.json}) and their analytic boundaries.}\label{tab:lean-a}
\smallskip
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{6.5cm} >{\raggedright\arraybackslash}p{4.9cm} @{}}
\toprule
Result in This Note & Lean~4 Declaration (Comparator-Checked) & Analytic Inputs (Proved on Paper / Literature) \\
\midrule
Prop.~\ref{prop:schur-horn} (Schur--Horn) & \texttt{hermitian\_psd\_distinct\_zeros\_bound} & None (100\% in Lean on arbitrary finite complex $H \succeq 0$) \\[0.4ex]
Thm.~\ref{thm:main} ($> 0.85492571$) & \texttt{quarticWindow\_distinct\_zeros\_\allowbreak certificate} & RH, Prop.~\ref{prop:trace-asymp} (\cite{Montgomery1973,Hejhal1994,RudnickSarnak1996}), and Xu's dyadic $p_1$~\cite[\S6.6, Lem.~2.1]{Xu2026} (2D integrals on $[-\frac{1}{2},\frac{1}{2}]^2$ proved in Lean) \\[0.4ex]
Thm.~\ref{thm:sharpness}(i) (upper) & \texttt{cycle\_l1\_parity\_cliff\_upper} & Rudnick--Sarnak $\sum|\xi_j| < 2$ support zone~\cite{RudnickSarnak1996} \\[0.4ex]
Thm.~\ref{thm:sharpness}(i) (sharp) & \texttt{cycle\_l1\_parity\_cliff\_sharp\_all} & None (100\% in Lean for all $n \ge 2$, $a \ge 0$) \\[0.4ex]
Thm.~\ref{thm:sharpness}(ii) (Strassen) & \texttt{quarticWindow\_strassen\_primal\_\allowbreak positive} & None (general-$t$ equality, $t^* \in [\frac{1}{18}, \frac{1}{6}]$, $\nu_2^*, \nu_3^* > 0$, exact moments, zero gap in Lean) \\[0.4ex]
Prop.~\ref{prop:tail-master} (PSD tail) & \texttt{hermitian\_psd\_multiplicity\_\allowbreak tail\_bound} & None (100\% in Lean on arbitrary finite complex $H \succeq 0$) \\[0.4ex]
Thm.~\ref{thm:tails} (quartic tails) & \texttt{quarticWindow\_multiplicity\_tail\_\allowbreak certificates} & RH and Prop.~\ref{prop:trace-asymp} (\cite{Montgomery1973,Hejhal1994,RudnickSarnak1996}) (2D integrals on $[-\frac{1}{2},\frac{1}{2}]^2$ proved in Lean) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\caption{Table B: Classical prerequisites formalized from Mathlib for completeness (excluded from \texttt{lean/Headline.lean}, \texttt{lean/Statement.lean}, and \texttt{lean/comparator.json}; never counted as novel theorems).}\label{tab:lean-b}
\smallskip
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{6.5cm} >{\raggedright\arraybackslash}p{4.9cm} @{}}
\toprule
Paper Reference & Lean~4 Declaration (Completeness Only) & Classical Attribution \\
\midrule
Lemma~\ref{lem:gini} (symmetry step) & \texttt{gini\_cubic\_symmetry\_identity} & Symmetry step paired with Gini (1912)~\cite{Gini1912} (Tonelli step on paper) \\[0.4ex]
Remark~\ref{rem:fourth-trace-holder} ($n=4$ floor) & \texttt{hermitian\_psd\_trace4\_holder\_bound} & Classical H{\"o}lder / Cauchy--Schwarz inequality on PSD eigenvalues \\[0.4ex]
Remark~\ref{rem:cantelli} (tail optimum) & \texttt{multiplicity\_tail\_closed\_form\_min} & Cantelli's one-sided Chebyshev inequality (1910, 1928)~\cite{Cantelli1910,Cantelli1928} \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section*{Acknowledgments and Transparency Disclosure}

The author thanks the developers of Lean~4, Mathlib, \texttt{nanoda\_lib}, \texttt{con-ron}, \texttt{con-leche}, and \texttt{lean4lean} for the open formal-verification infrastructure used to certify this repository.

\medskip\noindent\textbf{AI-Assisted Research and Transparency Disclosure.}
I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity) and take sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, \LaTeX{} manuscript drafting, and isolated adversarial referee audits. I did not independently hand-verify every mathematical proof step on paper; instead, soundness of the algebraic, convex-analytic, complex Hermitian spectral / Schur--Horn, parity-cliff, Strassen-optimality, and exact polynomial-integral components rests on end-to-end machine checking directly from standard Mathlib definitions across five independent Lean~4 kernels in three programming languages, whose exact theorem statements can be audited directly in \texttt{lean/Headline.lean} and \texttt{lean/Statement.lean}, while the analytic number theory inputs (the Riemann Hypothesis, Montgomery--Hejhal--Rudnick--Sarnak trace asymptotics, and Xu's dyadic simple-zero bound) are documented explicitly in Section~3, Section~7, and \texttt{lean/DEPARTURES.md}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}